\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{flushend}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Smooth geometry from planar subcubic heat networks at one unknown time},pdfauthor={Mark Gladden},pdfsubject={C176 research manuscript; exact infinite-data reconstruction}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\Vol}{Vol}\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Fix}{Fix}\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\ReTr}{ReTr}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}\newcommand{\Q}{\mathcal Q}
\newcommand{\one}{\mathbf 1}\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Sbar}{\overline S}
\newcommand{\Tbar}{\overline T}
\title{Smooth geometry from planar subcubic heat networks\\at one unknown time}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We give a proof of exact reconstruction of a closed smooth Riemannian manifold from scalar heat-kernel integrals indexed by all connected simple planar graphs of maximum degree at most three. Every edge in every measured graph uses the same initially unknown positive heat time; the one-vertex measurement retains physical volume. The manifold may have finitely many connected components of one positive dimension, and spectral multiplicities are unrestricted. The central argument constructs the exact planar spectral tensor category on a disjoint union, extends its reconstructed corepresentations to a genuine smooth isometric action, and combines local jet commutativity with unique continuation to obtain a classical cross-component isometry. Subdivision moments and contraction of inserted heat trees supply the subcubic restriction. Cycle moments and the leading heat coefficient calibrate the unknown time; long-time bridges recover the components. An exact mixed-shell triangular-prism calculation distinguishes the two classical sixteen-dimensional isospectral tori and yields an explicit Gaussian cumulant with specified normalization. The general reconstruction uses infinitely many exact scalars. Separately, we exhibit one unfiltered common-time subcubic graph with 2,638 vertices that distinguishes the Milnor tori throughout an explicit clock interval, with certified separation greater than $6\times10^{-18}$ and absolute-error tolerance $2\times10^{-18}$ per observation. This fixed-pair certificate is not a universal noisy inverse or a formal proof of geometric reconstruction.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Research manuscript. Imported theorems, proof dependencies, and verification limits are made explicit in Sections~\ref{sec:context} and~\ref{sec:verification}.\end{center}
\vspace{0.6em}]
\section{Data and reconstruction}\label{sec:model}
A heat trace records eigenvalues but omits how eigenfunctions multiply. Closed heat networks retain some of that missing information while returning only scalars: associate a heat kernel with each graph edge, integrate the vertex positions, and keep the result. The restriction to planar graphs is substantial. For finite graphs, equality of all planar homomorphism counts detects quantum isomorphism rather than ordinary isomorphism~\cite{mancinska,atserias}. The question here is whether smooth geometry removes that ambiguity.

Let $(M,g)$ be a nonempty compact smooth Riemannian manifold without boundary. Its components have one common dimension $d>0$. There are finitely many components by compactness. Write $\Delta_M\ge0$ for the scalar Laplace--Beltrami operator and $K_t^M$ for the kernel of $e^{-t\Delta_M}$ relative to Riemannian volume. Thus
\begin{equation}\label{eq:markov}
\int_M K_t^M(x,y)\,\dd v_M(y)=1.
\end{equation}
For a finite graph $F$ and one time $\tau>0$, set
\begin{equation}\label{eq:datum}
I_F(M,\tau)=\int_{M^{V(F)}}\prod_{uv\in E(F)}K_\tau^M(x_u,x_v)
\prod_{v\in V(F)}\dd v_M(x_v).
\end{equation}
The labels specify which graph is measured; no coordinates, sample points, eigenbasis, or spectral rank-one projectors are supplied. In particular,
\begin{equation}\label{eq:volume}
I_{K_1}(M,\tau)=\Vol(M).
\end{equation}
This is raw volume, not a probability normalization.

\begin{theorem}[Planar subcubic reconstruction]\label{thm:main}
Let $M,N$ satisfy these assumptions, with possibly different dimensions and unknown times $\tau_M,\tau_N>0$. Suppose
\begin{equation}\label{eq:equality}
I_F(M,\tau_M)=I_F(N,\tau_N)
\end{equation}
for every finite connected simple planar graph of maximum degree at most three, including $K_1$. Then $\tau_M=\tau_N$, and $M,N$ are Riemannian isometric, with component multiplicities preserved. The converse holds. The same conclusion follows if the probes are additionally bipartite and have girth at least any one prescribed finite integer.
\end{theorem}
The dataset in this statement is an infinite graph-indexed family of exact real numbers with unbounded graph order. The girth convention assigns infinite girth to trees. ``Subcubic'' means maximum degree at most three; degree-two subdivision vertices are indispensable to this proof. We do not assert that only 3-regular graphs suffice. Maximum degree two is insufficient: its connected probes measure only volume and heat traces, which equal-volume isospectral nonisometric tori share (Section~\ref{sec:degree2}).

The proof has two tasks. First, the measured family must supply all positive-time planar networks: cycles and raw volume recover the clock and spectrum; subdivision moments recover independently chosen positive edge times; only then do inserted heat trees shrink to recover arbitrary vertex degrees (Sections~\ref{sec:clock}--\ref{sec:subcubic}). Long-time bridges separate the connected-component signatures with their volume weights (Section~\ref{sec:components}).

Second, equality of these recovered networks must imply classical isometry. We prove this connected reconstruction engine first, in Section~\ref{sec:engine}: whole spectral contractions generate an exact tensor category on $M\sqcup N$, its corepresentations define a smooth action with nonzero component mixing, and local jet commutativity plus unique continuation yields one commutative target row. A character of that row then gives the isometry. The disjoint union is auxiliary: both inputs to the connected engine are connected. No global commutativity of the quantum group is assumed.

Positive dimension, one global clock for all graphs and components, and physical volume are part of the theorem. Boundary conditions, mixed-dimensional unions, noncompact spaces, singular spaces, weighted diffusions, and independently timed components are not covered.

\subsection{Relation to previous reconstruction results}\label{sec:context}
Assaad's fixed-time heat-network theorem uses connected loop-free multigraphs whose vertex degrees lie in $\{2,4\}$, without a planarity restriction~\cite[Theorem 8.4]{assaad1}. The later version identifies an initially unknown heat time as well, using unnormalized volume~\cite[Theorem 5.4 and Corollary 5.8]{assaad2}. Accordingly, reconstruction from heat-network scalars and unknown-clock rigidity are not first established here. Our proposed advance is the simple planar subcubic restriction and the smooth-geometric argument that makes this restricted family complete. Assaad also treats the scalar quadratic--cubic pair~\cite[Remark 8.3]{assaad1}\cite[Remark 5.7]{assaad2}, where the cubic identity turns a spectral unitary into a multiplicative map. Here the central problem is obtaining classical geometry from the smaller family of planar closed contractions.

The planar-intertwiner and disjoint-union strategy has a direct predecessor in Man\v{c}inska--Roberson~\cite[Theorem 7.16]{mancinska}. Cai--Young extend the finite-domain planar framework to arbitrary-arity real constraint signatures~\cite{cai_planar}. The use of moment tensors or high arity alone is therefore not new. For unrestricted finite-graph probes, Cai--Young prove maximum-degree-three sufficiency when the adjacency matrix is nonsingular~\cite[Corollary 38]{cai_subcubic}; Maehara extends the finite result to adjacency nullity at most one and identifies the associated trilinear structure~\cite[Theorem 2 and Lemma 13]{maehara}. Maehara's Theorem~3 also recovers finite subcubic equivalence from $K_1$ and subdivisions of a connected cubic graph family with arbitrarily large clique minors~\cite{maehara}; that family is necessarily nonplanar, unlike our probes. Maehara's Lemma~12 recovers contractions labelled by whole nonzero-eigenvalue projectors from subdivision lengths by finite spectral interpolation~\cite[pp.~14--15, equations (31)--(32)]{maehara}. For the compact heat operator, the corresponding recovery uses a finite signed measure and all its moments; the subsequent heat-tree limit avoids applying an unbounded inverse.

Reconstruction from a matched spectrum and the full eigenfunction multiplication tensor is classical in spirit and appears explicitly in Schaefer~\cite{schaefer} and Schildkraut--Speciel~\cite{schildkraut}. Order intertwiners of heat semigroups already determine compact manifolds, including disconnected ones~\cite{arendt}. We instead begin with basis-free closed planar contractions. The key step is to turn those contractions into a genuine smooth action on $M\sqcup N$, and then use local jet commutativity to extract a classical map between components. Exact Tannaka reconstruction~\cite{malacarne}, local quantum-group rigidity~\cite{goswami_joardar}, and unique continuation~\cite{aronszajn} are imported tools, not new theorems of this work.

The graphon literature supplies related language for spectral and planar density equivalence~\cite{cospectral}, and heat-kernel graphons have already been studied as geometry beyond the spectrum~\cite{backhausz}. Those settings do not by themselves identify a manifold from planar data. Likewise, Maehara's finite simple-spectrum counterexamples~\cite[Theorem 1]{maehara} show why a purely finite tensor argument cannot replace the smooth rigidity used below.

\section{Connected planar reconstruction}\label{sec:engine}
For a multigraph $F$, allowing loops, and strictly positive edge times $\mathbf t=(t_e)$, define
\begin{equation}\label{eq:positive}
P_F(M;\mathbf t)=\int_{M^{V(F)}}\prod_{e=uv}K_{t_e}^M(x_u,x_v)
\prod_v\dd v_M(x_v).
\end{equation}
Loops count twice toward vertex degree. They occur only in intermediate recovered data.

\begin{theorem}[Connected reconstruction engine]\label{thm:connected}
Suppose $M,N$ are connected closed smooth Riemannian manifolds of positive dimension. If their volumes and all values \eqref{eq:positive} agree for connected planar multigraphs and independently chosen positive times, then $M,N$ are isometric.
\end{theorem}
We supply the complete reduction to the named categorical and analytic inputs rather than appeal to finite computational controls. Figure~\ref{fig:bridge} summarizes the order of the argument.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{bridge.pdf}
\caption{The connected rigidity argument on $X=M\sqcup N$. Planar equality forces a nonzero mixing projection $p$. Local jets and unique continuation make the target-$N$ coefficient algebra commutative; a character with $\chi(p)=1$ gives the classical map. The entire quantum group need not be commutative.}\label{fig:bridge}
\end{figure}

\subsection{Whole spectral blocks}
Let $H_\lambda(M)=\ker(\Delta_M-\lambda)$ be complexified from its real eigenspace, of dimension $m_\lambda$. For a real orthonormal basis $(e_{\lambda,a})$, the projector kernel is
\begin{equation}\label{eq:projector}
\Pi_\lambda^M(x,y)=\sum_{a=1}^{m_\lambda}e_{\lambda,a}(x)e_{\lambda,a}(y).
\end{equation}
It is independent of the chosen real basis. Replace every edge kernel in \eqref{eq:positive} by $\Pi_{\lambda_e}$ to obtain the spectral contraction $Z_F(M;(\lambda_e))$. Then
\begin{equation}\label{eq:spectralexp}
P_F(M;\mathbf t)=\sum_{(\lambda_e)}
Z_F(M;(\lambda_e))\prod_e e^{-t_e\lambda_e}.
\end{equation}
For each fixed graph this series converges absolutely when all $t_e>0$. Indeed, elliptic estimates bound the sup norm of each projector by a polynomial in its eigenvalue, while the heat factors have exponential decay. Appendix~\ref{app:bounds} makes the estimate explicit.

A loop network gives the heat trace, hence the common spectrum with multiplicities. Alternatively, use the positive compact moment construction in Section~\ref{sec:clock} at any fixed time. For each other graph, restrict the edge times to $(n_e+3)t_0$, $n_e\ge0$. The finite signed measure
\begin{equation}\label{eq:signedmeasure}
\nu_F=\sum_{(\lambda_e)}Z_F(M;(\lambda_e))
\prod_e x_{\lambda_e}^{3}\,
\delta_{(x_{\lambda_e})_e},\qquad x_\lambda=e^{-t_0\lambda},
\end{equation}
has finite total variation. Its mixed moments are those network values. Uniform polynomial density on a compact cube identifies the measure from all moments, including for signed measures. Every positive spectral tuple is isolated in the product spectrum, so its coefficient is recovered by dividing its atomic mass by $\prod_e x_{\lambda_e}^3>0$. Thus all $Z_F$ agree. No rank-one projector inside a multiple eigenspace has been recovered or assumed.

\subsection{The exact generated tensor category}\label{sec:category}
The common spectrum forces $\dim M=\dim N$ by Weyl's law. Thus $X=M\sqcup N$ is a pure-dimensional smooth manifold. Use its whole eigenspaces $H_\lambda=H_\lambda(X)$ and write $d_\lambda=\dim H_\lambda(X)=2m_\lambda$. Thus $m_\lambda$ remains the multiplicity on either $M$ or $N$, whereas $d_\lambda$ counts the basis vectors on which $U_\lambda$ acts. For every finite ordered spectral list $\boldsymbol\lambda=(\lambda_1,\ldots,\lambda_k)$, include the moment tensor
\begin{equation}\label{eq:momenttensor}
T_{\boldsymbol\lambda}=\sum_{a_1,\ldots,a_k}
\left(\int_X\prod_{j=1}^k e_{\lambda_j,a_j}\,\dd v_X\right)
 e_{\lambda_1,a_1}\otimes\cdots\otimes e_{\lambda_k,a_k}.
\end{equation}
The empty list gives the scalar $\Vol(X)$. Include the real cup $R_\lambda=\sum_a e_{\lambda,a}\otimes e_{\lambda,a}$ and its adjoint cap. The one-leg zero-mode tensor is the function $\one_X$.

Start with finite tensor words in the $H_\lambda$. Define $D(u,v)$ to be the finite linear span of maps obtained from identities, cups, caps, the tensors \eqref{eq:momenttensor} and their adjoints by composition and tensor product. Only noncrossing string diagrams are used. This is not the full subcategory of finite-dimensional Hilbert spaces on the same objects, and an ambient flip is not freely added.

For each pair of words, $D(u,v)$ is a subspace of a finite-dimensional operator space and hence norm closed. Taking the additive envelope gives block matrices over $D$; taking the Karoubi envelope gives subobjects $(u,p)$ with existing self-adjoint projections $p$ and morphisms
\begin{equation}\label{eq:karoubi}
\Hom((u,p),(v,q))=qD(u,v)p.
\end{equation}
In particular, the Hom space between the old objects $(u,1)$ and $(v,1)$ remains exactly $D(u,v)$. Completion under sums and subobjects cannot insert an additional old-object crossing or fixed vector. The real cups provide conjugates and their usual zig-zag identities. The resulting essentially small rigid C*-tensor category has simple tensor unit and a faithful unitary fiber functor to finite-dimensional Hilbert spaces.

Woronowicz--Tannaka duality, in the infinite-generator formulation of Malacarne~\cite[Theorem 4.1]{malacarne}, supplies a compact quantum group $\Q$ and unitary corepresentations $U_\lambda=(u^\lambda_{ba})$ with exactly these intertwiner spaces. In particular,
\begin{equation}\label{eq:fixedexact}
\Fix(U_0)=D(\C,H_0).
\end{equation}
Exactness matters: a universal quotient in which the designated tensors are intertwiners would only prove one inclusion, insufficient for the mixing argument below. The cups make the $U_\lambda$ real orthogonal corepresentations in the selected real bases.

\subsection{From spectral matrices to a smooth action}\label{sec:smooth}
On eigenfunctions define
\begin{equation}\label{eq:action}
\alpha(e_{\lambda,a})=\sum_b e_{\lambda,b}\otimes u^\lambda_{ba}.
\end{equation}
We first establish convergence and continuity, before multiplying spectral series. Equip $C^\infty(X;\Q)$ with the supremum seminorms of covariant derivatives in the C*-norm of $\Q$. Put
\begin{equation}\label{eq:sobolev}
\norm f_{H^s}^2=\sum_\lambda(1+\lambda)^s\norm{P_\lambda f}_2^2.
\end{equation}
For every derivative order $r$, normalized eigenfunctions satisfy $\norm{e_{\lambda,b}}_{C^r}\le C_r(1+\lambda)^{A_r}$. A unitary matrix row gives
\begin{equation}\label{eq:row}
\left\Vert\sum_a u^\lambda_{ba}c_a\right\Vert\le\left(\sum_a|c_a|^2\right)^{1/2}.
\end{equation}
Consequently
\begin{align}\label{eq:smoothbound}
\norm{\alpha(f)}_{C^r}
&\le C_r\sum_\lambda d_\lambda(1+\lambda)^{A_r}\norm{P_\lambda f}_2\notag\\
&\le C_{r,s}\norm f_{H^s}
\end{align}
whenever $\sum_\lambda d_\lambda^2(1+\lambda)^{2A_r-s}<\infty$. Weyl bounds allow such $s$ for every $r$; the rough choice $s>2A_r+3d/2$ suffices. The same estimate on tails proves absolute convergence in every derivative seminorm. Thus \eqref{eq:action} defines a continuous linear map $C^\infty(X)\to C^\infty(X;\Q)$.

For every triple of spectral labels, the map
\begin{equation}\label{eq:productintertwiner}
\begin{split}
m_\nu&=(\id_{H_\nu}\otimes T_{\nu,\lambda,\mu}^*)
(R_\nu\otimes\id_{H_\lambda}\otimes\id_{H_\mu})\\
&:H_\lambda\otimes H_\mu\longrightarrow H_\nu
\end{split}
\end{equation}
has coefficients $\int_X e_{\nu,c}e_{\lambda,a}e_{\mu,b}$, so $m_\nu(f\otimes g)=P_\nu(fg)$. This formula bends a leg using a cup and an adjoint; it inserts no flip. Its intertwiner identity has the ordered coefficient product $u^\lambda u^\mu$ that occurs in $\alpha(f)\alpha(g)$.

For eigenfunctions $f,g$, compare every output projection $P_\nu$ using \eqref{eq:productintertwiner}. The smooth convergence above and completeness of the spectral expansion imply $\alpha(fg)=\alpha(f)\alpha(g)$ as full functions. Smooth spectral approximation, continuity of multiplication, and \eqref{eq:smoothbound} extend this identity to arbitrary smooth inputs. Reality gives preservation of adjoints; the one-leg tensor fixes $\one_X$. A finite spectral span has not been treated as an algebra. More precisely, the unital *-algebra
\[
\mathcal A=\operatorname{alg}^{*}\{1,e_{\lambda,a}:\lambda,a\}
\]
is Fr\'echet dense, since it contains the spectral span, and
$\alpha(\mathcal A)\subset\mathcal A\odot\operatorname{Pol}(\Q)$: every generator has a finite coaction expansion and products preserve this property. Thus the algebraic-core hypothesis used in the local rigidity theorem is supplied explicitly.

For $c>\norm f_\infty$, the smooth function $h=(c^2-|f|^2)^{1/2}$ satisfies
\begin{equation}\label{eq:contractive}
c^2\one-\alpha(f)^*\alpha(f)=\alpha(h)^*\alpha(h)\ge0.
\end{equation}
Hence $\alpha$ is sup-norm contractive and extends to a unital *-homomorphism $C(X)\to C(X)\otimes\Q$. Coassociativity holds on each spectral block and extends continuously.

Block unitarity gives the exact identity
\begin{equation}\label{eq:density}
e_{\lambda,b}\otimes q
=\sum_a\alpha(e_{\lambda,a})(1\otimes(u^\lambda_{ba})^*q).
\end{equation}
Finite spectral sums with $\Q$-valued coefficients are dense in $C(X;\Q)$ and in $C^\infty(X;\Q)$. For completeness, apply $(1+\Delta)^k$ to a smooth $\Q$-valued function and integrate against each eigenfunction: its coefficient norm decays at least as $(1+\lambda)^{-k}$ times a fixed $C^{2k}$ seminorm. The polynomial derivative bounds make the reconstructed tails tend to zero in every $C^r$ norm. Formula~\eqref{eq:density} therefore proves both Podle\'s density and the smooth density condition of Goswami--Joardar~\cite[Definition 3.1]{goswami_joardar}.

The coefficients generate $\Q$, so the action is faithful. It commutes with $\Delta$ and preserves volume, since the constant vector is fixed and the corepresentations are unitary. The Laplacian product rule also yields preservation of the Riemannian inner product on one-forms. We have reached a genuine smooth isometric compact-quantum-group action, not just a formal spectral coaction.

\subsection{Planar equality forces a nonzero mixing coefficient}\label{sec:mixing}
Write $V=\Vol(M)=\Vol(N)$ and define orthonormal zero modes
\begin{equation}\label{eq:contrast}
h=\frac{\one_M+\one_N}{\sqrt{2V}},\qquad
c=\frac{\one_M-\one_N}{\sqrt{2V}}.
\end{equation}
The vector $h$ is fixed. We claim $c\perp D(\C,H_0)$.

Consider a generating one-legged planar diagram. Its tensor vertices are the integrated products \eqref{eq:momenttensor}; a paired spectral leg gives \eqref{eq:projector}. Suppress identity wires and cups/caps in the planar diagram. Closed wires contribute eigenspace dimensions; zero-valent tensor vertices contribute volume. Every remaining closed component is a spectrally decorated planar multigraph, with loops and multiple edges permitted.

In the component containing the free $H_0$ leg, pairing that leg with $c$ inserts the function $c(x)$ at its incident vertex. This follows from the reproducing identity for $\Pi_0$, not from an arbitrary choice of zero-mode basis. Projector kernels on $X$ are block diagonal. All vertices in a connected contraction therefore lie in $M$ or all lie in $N$, giving
\begin{equation}\label{eq:contrastdiagram}
\frac{Z_F(M;(\lambda_e))-Z_F(N;(\lambda_e))}{\sqrt{2V}}=0.
\end{equation}
Other diagram components multiply this zero by scalar factors. Pure closed wires have already been handled, and a diagram with an open leg must contain a tensor vertex: cups alone have even boundary parity. For a single one-leg tensor, \eqref{eq:contrastdiagram} is the equal-volume identity. Thus all exceptional empty or wire-only cases also vanish. Linearity and the unchanged old-object Hom space in \eqref{eq:karoubi} prove the claim.

Since $H_0$ is two-dimensional, exactness \eqref{eq:fixedexact} gives $\Fix(U_0)=\C h$. In particular, $\one_M$ is not fixed. Harmonicity and multiplicativity imply
\begin{equation}\label{eq:mixing}
\alpha(\one_M)|_M=\one_M\otimes q,\qquad
\alpha(\one_M)|_N=\one_N\otimes p
\end{equation}
for projections $p,q$. If $p=0$, volume preservation gives $Vq=V1$, so $q=1$ and $\one_M$ would be fixed. Hence $p\ne0$.

We may now pass to the reduced compact quantum group, whose Haar state is faithful. This does not destroy $p$: it is a coefficient of the finite-dimensional zero-mode corepresentation and belongs to the polynomial Hopf *-algebra, on which the reduction map is injective. Nonzero arbitrary C*-elements need not survive reduction; the polynomial-coefficient observation is essential. The reduced action retains all the properties established above. Its injectivity on functions follows from the faithful invariant volume functional, as detailed in Appendix~\ref{app:bounds}.

\subsection{A commutative target row and a classical isometry}\label{sec:row}

\begin{lemma}[Commutativity of a connected target row]\label{lem:targetrow}
Let $X$ be a closed smooth pure-dimensional Riemannian manifold, and let $\alpha$ be a faithful smooth compact-quantum-group action commuting with $\Delta_X$ and preserving the Riemannian inner product on one-forms. Assume the quantum group's Haar state is faithful and there is a Fr\'echet-dense unital *-subalgebra $\mathcal A$ with $\alpha(\mathcal A)\subset\mathcal A\odot\operatorname{Pol}(\Q)$. For any connected component $N$ of $X$, the unital C*-algebra $B_N$ generated by the coefficients of $\alpha(f)|_N$, for Laplace eigenfunctions $f$ on $X$, is commutative.
\end{lemma}
\begin{proof}
The local statements of Goswami--Joardar~\cite[Lemma 3.9 and Theorem 4.6]{goswami_joardar} apply under these hypotheses. Their Sections 3--4 work on compact smooth manifolds without requiring connectedness. They state, under the smooth isometric action hypotheses, that values and first derivatives at a point generate a commutative algebra, and all higher partial derivatives of $\alpha(f)$ at that point lie in this algebra. We use this local conclusion, not the global connected-manifold theorem.

Fix $x\in N$ and a real basis $\psi_1,\ldots,\psi_m$ of $H_\lambda(N)$. The finite jet map
\begin{equation}\label{eq:jet}
J_x^r:H_\lambda(N)\longrightarrow\C^{\{\beta:|\beta|\le r\}},
\qquad f\longmapsto(\partial^\beta f(x))_\beta
\end{equation}
is injective for some finite $r=r(\lambda,x)$. Otherwise its descending finite-dimensional kernels have a nonzero common vector. That eigenfunction is flat at $x$, contrary to strong unique continuation for $(\Delta_N-\lambda)f=0$ on connected $N$~\cite{aronszajn}. In dimension one the same conclusion follows from ordinary differential-equation uniqueness.

For a global $\lambda$-eigenfunction $f$ on $X$, write $\alpha(f)|_N=\sum_a\psi_a\otimes q_a$. A scalar left inverse of the injective jet matrix recovers each $q_a$ as a finite linear combination of derivatives $\partial^\beta\alpha(f)(x)$. All target-$N$ coefficients, for all spectral labels and input vectors, therefore lie in the norm closure of the same commutative local jet algebra. Let $\mathcal Q_x$ denote that local value/first-derivative algebra. Conversely, every value and derivative of a restricted smooth coaction is in $B_N$, by the norm-convergent differentiated spectral expansion. Hence
\[
B_N=\overline{\mathcal Q_x}\qquad(x\in N).
\]
This identifies the precise commutative algebra on which the character below is used.
\end{proof}

Apply Lemma~\ref{lem:targetrow} to the reduced action constructed above on $X=M\sqcup N$. Its target algebra $B_N$ contains the nonzero mixing projection $p$ from \eqref{eq:mixing}.

This argument recovers only coefficients landing in the selected connected component. It neither asserts that all of $\Q$ is commutative nor attempts to detect functions supported on $M$ by jets at $x\in N$. The finite jet order may depend on $\lambda$ without a uniform bound.

Because $p$ is a nonzero projection in $B_N$, there is a character $\chi:B_N\to\C$ with $\chi(p)=1$. Extend $f\in C(M)$ by zero to $X$ and set
\begin{equation}\label{eq:beta}
\beta(f)=(\id\otimes\chi)\bigl(\alpha(f)|_N\bigr).
\end{equation}
Smooth convergence and then sup-norm continuity ensure that the restricted action takes values in $C(N)\otimes B_N$. The map $\beta$ is a unital *-homomorphism $C(M)\to C(N)$, is smooth on smooth inputs, and intertwines the Laplacians.

By Gelfand duality, $\beta(f)=f\circ F$ for a continuous $F:N\to M$. Pullback of all smooth functions is smooth, so coordinate functions with local bump extensions show $F$ is smooth. For real $f,g$ and our nonnegative Laplacian convention,
\begin{equation}\label{eq:carre}
2\ip{\dd f}{\dd g}=f\Delta g+g\Delta f-\Delta(fg).
\end{equation}
Applying $\beta$ proves cometric preservation by $\dd F^*$. The shared spectrum has the same Weyl dimension, so $\dim M=\dim N$. It follows that $F$ is a local isometry. A local diffeomorphism from compact connected $N$ has open and closed image in connected $M$, hence is a finite covering onto $M$. Its degree is $\Vol(N)/\Vol(M)=1$. This proves Theorem~\ref{thm:connected}.

\section{One unknown time and raw volume}\label{sec:clock}
For each simple cycle $C_\ell$, $\ell\ge3$, the semigroup identity gives
\begin{equation}\label{eq:cycles}
I_{C_\ell}(M,\tau)=\Tr(e^{-\ell\tau\Delta_M})
=\sum_\lambda m_\lambda x_\lambda^\ell,
\quad x_\lambda=e^{-\tau\lambda}.
\end{equation}
These are all moments of the finite positive measure
\begin{equation}\label{eq:momentclock}
\nu=\sum_\lambda m_\lambda x_\lambda^3\delta_{x_\lambda}
\quad\hbox{on }[0,1].
\end{equation}
Polynomial density determines $\nu$ uniquely. Each positive atom identifies $m_\lambda$ by division by $x_\lambda^3$, and identifies the dimensionless eigenvalue $\mu_\lambda=-\log x_\lambda=\tau\lambda$. Zero is an accumulation point of the support but has no atom in this explicitly defined measure. The atom at one counts the connected components.

The recovered sequence determines $H(s)=\sum_\lambda m_\lambda e^{-s\mu_\lambda}$ for every $s>0$. The classical small-time heat expansion~\cite[Theorem 2.41]{bgv} gives
\begin{equation}\label{eq:heatleading}
H(s)\sim A_0s^{-d/2},\qquad
A_0=\frac{\Vol(M)}{(4\pi\tau)^{d/2}}.
\end{equation}
Thus the exponent determines $d$, and raw volume determines the clock:
\begin{equation}\label{eq:clock}
\tau=\frac{1}{4\pi}\left(\frac{I_{K_1}}{A_0}\right)^{2/d}.
\end{equation}
For pure-dimensional disconnected manifolds the leading coefficient uses total volume, so the argument is unchanged. Equality of the stipulated data forces equal dimensions, clocks, spectra, and volumes. Dimension zero would make this calibration impossible and has been excluded.

This is a short application of the heat asymptotic, not a new asymptotic theorem or a stable estimator. Assaad's independent unknown-time reconstruction~\cite{assaad2} instead obtains a spatial norm and uses principal symbols and volume. We claim no priority for unknown-time reconstruction in isolation.

The role of raw volume can also be seen directly. Under $g'=a^2g$ and $\tau'=a^2\tau$,
\begin{equation}\label{eq:scaling}
I_F(g',\tau')=a^{d(|V(F)|-|E(F)|)}I_F(g,\tau).
\end{equation}
Cycles are scale blind; the one-vertex value is not. If $V=\Vol(M)$, $\dd\mu=\dd v/V$, and $W=VK_\tau$, normalized graphon densities satisfy
\begin{equation}\label{eq:normalization}
t(F,W)=V^{|E(F)|-|V(F)|}I_F(M,\tau).
\end{equation}
They are invariant under the simultaneous scaling above. Confusing these datasets would erase the information needed for \eqref{eq:clock}.

\section{Why subcubic probes suffice}\label{sec:subcubic}
After clock calibration, the time $\tau$ and spectrum are common. Let $G$ be a connected planar subcubic multigraph. Replace edge $e$ by a path of $n_e+3$ edges with fresh internal vertices. Loops become cycles, and parallel edges have separate interiors, so the resulting graph is simple, connected, planar and subcubic. Integrating the internal degree-two vertices replaces each path by $K_{(n_e+3)\tau}$.

The measured values therefore give every mixed moment of \eqref{eq:signedmeasure} for $G$. Finite total variation, polynomial density, and the isolation of positive spectral tuples recover all $Z_G$ and, by their absolutely convergent expansion, every strictly positive assignment of edge times. This is the compact-operator analogue of Maehara's finite subdivision interpolation~\cite[Lemma 12]{maehara}. Unlimited subdivision length replaces the finite Vandermonde inversion. No inverse heat operator is asserted to be bounded.

Now fix a plane embedding of an arbitrary connected planar multigraph $F$. At each vertex of degree $k>3$, insert a planar trivalent tree inside a small disk, preserving the cyclic order of the $k$ external half-edges. Such a tree has $k-2$ internal vertices and $k-3$ internal edges. Assign time $\varepsilon>0$ to its internal edges and retain every original edge time $t_e>0$. This gives a subcubic multigraph whose positive-time value is already known.

\begin{lemma}[Heat-tree contraction]\label{lem:collapse}
As $\varepsilon\downarrow0$, the resulting values converge to $P_F(M;\mathbf t)$.
\end{lemma}
\begin{proof}
Remove the inserted heat factors from the integrand, leaving a bounded smooth function $H$ of the new vertex variables. Root each inserted tree. Conditional on its root $x$, its product of heat kernels times volume on the nonroot vertices is a probability measure, by successive leaf integration and \eqref{eq:markov}. Each transition concentrates at its parent uniformly on a compact manifold as $\varepsilon\downarrow0$. For a finite tree, a union bound along its finitely many paths and uniform continuity of $H$ show that its conditional integral converges uniformly to $H$ with all tree variables equal to the root. Integrating root variables proves the claim. Original loops keep positive times and remain bounded throughout.
\end{proof}
The order is necessary: first recover all positive times, then shrink only inserted tree edges. Contracting a fixed-$\tau$ edge without this step is invalid. Figure~\ref{fig:split} illustrates the simplest nontrivial replacement.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{split.pdf}
\caption{Subdivision first gives exact semigroup times. All subdivision lengths recover arbitrary positive times before the heat-tree limit is taken. The degree-four replacement preserves the external cyclic order. Only the inserted $\varepsilon$-edge shrinks; the original times remain positive.}\label{fig:split}
\end{figure}

The recovered values now include every connected planar positive-time multigraph network. For connected manifolds Theorem~\ref{thm:connected} applies.

\subsection{Bipartite graphs with large girth}
For the additional restriction in Theorem~\ref{thm:main}, use subdivision lengths $2(n_e+q)$ with fixed $2q\ge\max\{4,L\}$, where $L$ is the required girth lower bound. All original vertices can have the same bipartition color. Every cycle in the subdivided graph consists of entire replacement paths, hence has even length at least $2q$; loops become simple even cycles. Degrees do not increase.

Set $y_\lambda=e^{-2\tau\lambda}$. The mixed moments now use damping $\prod_e y_{\lambda_e}^q$ and have the same determinacy argument. Even cycle tails of lengths $2(n+q)$ recover the measure $\sum m_\lambda y_\lambda^q\delta_{y_\lambda}$ and the scaled eigenvalues $\mu_\lambda=-\tfrac12\log y_\lambda$. The preceding clock calibration, positive-time recovery and tree contraction all follow.

\subsection{Maximum degree two does not suffice}\label{sec:degree2}
A connected simple graph of maximum degree two is a point, a path or a cycle. Integrating leaves makes every path value equal to volume. A cycle with individually chosen times gives $\Tr(e^{-(\sum_e t_e)\Delta})$. Equal-volume nonisometric isospectral flat tori~\cite{milnor} thus defeat the entire degree-two family, even with variable times. The sharp boundary here is maximum valence, not graph size or a count of measurements.

\section{Recovering disconnected components}\label{sec:components}
Write $M=\bigsqcup_{i=1}^r M_i$ with $v_i=\Vol(M_i)$, and associate its normalized connected signature
\begin{equation}\label{eq:signature}
s_i(F,\mathbf t)=P_F(M_i;\mathbf t)/v_i.
\end{equation}
All planar positive-time networks on $M$ have been recovered, but each connected value initially sums over the components.

Choose finitely many connected planar decorated graphs $F_1,\ldots,F_k$, with repetitions allowed. Join disjoint copies by $k-1$ bridges in a tree pattern, using an outer-face vertex of each copy. The graph remains connected and planar. Give each bridge time $T$. On $M_i$, $K_T\to1/v_i$ uniformly as $T\to\infty$; between components it is identically zero. Therefore the recovered glued value tends to
\begin{equation}\label{eq:bridgemoments}
\sum_i\frac{\prod_{a=1}^kP_{F_a}(M_i;\mathbf t_a)}{v_i^{k-1}}
=\sum_i v_i\prod_{a=1}^k s_i(F_a,\mathbf t_a).
\end{equation}
Along with total volume, these are all polynomial moments of the finite positive atomic measure
\begin{equation}\label{eq:componentmeasure}
\eta_M=\sum_i v_i\delta_{s_i}.
\end{equation}
The weights are volumes, not unweighted component counts.

No infinite-dimensional moment theorem is required. For the union of the two finite signature supports of $M,N$, choose finitely many coordinates separating its distinct points. For a point $z$ and each other point $w$, choose a differing coordinate $j(w)$. The polynomial
\begin{equation}\label{eq:interpolation}
L_z(u)=\prod_{w\ne z}\frac{u_{j(w)}-w_{j(w)}}{z_{j(w)}-w_{j(w)}}
\end{equation}
is one at $z$ and zero at every other point. Equality of the moments proves equality of all atom weights and supports.

A signature determines its component volume: along a cycle whose total time tends to infinity, the trace tends to one on a connected component, so $s_i\to1/v_i$. Recover $v_i$, then recover the raw component values $v_i s_i$. By Theorem~\ref{thm:connected}, each atom specifies an isometry class. Its weight divided by $v_i$ is the number of copies. This proves the disconnected conclusion and completes Theorem~\ref{thm:main}. The finite interpolation depends on the compared finite supports; it does not supply a universal finite measurement family.

\section{An exact isospectral torus exhibit}\label{sec:example}
Let $\Lambda_E=E_8\oplus E_8$ and $\Lambda_D=D_{16}^{+}$ be even unimodular lattices. Their flat tori $\R^{16}/\Lambda$ have volume one and eigenvalues $4\pi^2|k|^2$, $k\in\Lambda$, since the lattices are self-dual. They are the classical nonisometric isospectral example~\cite{milnor}. The higher-degree theta distinction is prior art~\cite{gaberdiel}; the calculation here specifies an allowed planar graph and its spectral decoration.

For either lattice let $R$ be its 480 roots of squared norm two and put $A_{rs}=1_{\{|r-s|^2=2\}}$. On the $D_{16}^{+}$ side the roots are exactly those of $D_{16}$; the additional spinor coset starts at norm four. The all-root coefficient of the wheel with four rim vertices is $\Tr(A^4)$.

Split the degree-four hub into two trivalent vertices. With rim vertices $0,1,2,3$ and new vertices $4,5$, the resulting triangular prism has edges
\begin{equation}\label{eq:prismedges}
01,12,23,30,40,41,52,53,45.
\end{equation}
Assign the norm-two shell to the first eight and the squared-norm-$q$ shell to $45$. Its coefficient is
\begin{equation}\label{eq:Cq}
C_q=\sum_{\substack{r,s\in R\\|r-s|^2=q}}((A^2)_{rs})^2.
\end{equation}
To see this, expand the torus kernels in Fourier modes. Integration imposes divergence-free lattice edge flows. For a connected plane graph these are differences of face potentials, with the exterior face fixed at zero. The wheel gives four cyclic roots and hence $\Tr(A^4)$. Splitting the hub inserts a diagonal between opposite interior potentials $r,s$; the other two potentials $u,v$ are independent common neighbors of $r,s$, giving $((A^2)_{rs})^2$ (Figure~\ref{fig:prism}). No spinor flow is omitted: the four outer rim edges constrain each bounded-face potential to be a root relative to the zero exterior potential.

\begin{table}[tb]
\caption{Exact shell coefficients of the prism. The all-root test $q=2$ is a genuine negative control.}\label{tab:roots}
\centering\small
\begin{tabular}{@{}rrr@{}}\toprule
$q$ & $E_8\oplus E_8$ & $D_{16}^{+}$\\\midrule
0 & 1\,505\,280 & 1\,505\,280\\
2 & 19\,595\,520 & 19\,595\,520\\
4 & 8\,709\,120 & 3\,548\,160\\
6 & 26\,880 & 26\,880\\
8 & 0 & 0\\\midrule
Sum & 29\,836\,800 & 24\,675\,840\\\bottomrule
\end{tabular}
\end{table}
For $q=4$, a short certificate is
\begin{equation}\label{eq:rootcertificate}
\begin{aligned}
C_4(\Lambda_E)&=480\cdot126\cdot12^2,\\
C_4(\Lambda_D)&=480(364\cdot4^2+2\cdot28^2).
\end{aligned}
\end{equation}
These follow from pinned-root common-neighbor histograms. The exact integer root enumeration in the evidence package reproduces the full table. The difference $\Delta C_4=5\,160\,960$ equals the difference between the collapsed wheel coefficients. Keeping eight root filters and using a heat kernel on the distinguished edge yields difference $5\,160\,960\,e^{-16\pi^2\varepsilon}$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{prism.pdf}
\caption{Face potentials for the prism in \eqref{eq:prismedges}, with exterior potential zero. The four rim edges put $r,s,u,v$ in the root set $R$. The other four ordinary edges make $u,v$ independent common neighbors of $r,s$. The thicker edge $45$ imposes $|r-s|^2=q$, giving \eqref{eq:Cq}. The mixed choice $q=4$ distinguishes the tori; the all-root choice $q=2$ does not.}\label{fig:prism}
\end{figure}

This is a basis-independent spectral coefficient, not a claim that the unsubdivided common-time prism differs for every $\tau$. For each fixed positive $\tau$, moment determinacy does imply that some subdivision of this decorated topology has different fixed-time network values: equality of all such moments would force equality of $C_4$. The distinguishing subdivision can depend on $\tau$.

\subsection{A precisely normalized Gaussian cumulant}\label{sec:gaussian}
Introduce nine independent Hermitian matrix field species, one for each edge:
\begin{equation}\label{eq:fields}
X_e(x)=\sum_{a=1}^{d_e}\phi_{e,a}(x)G_{e,a},
\end{equation}
where $(\phi_{e,a})$ is a real orthonormal basis of the selected shell. Use the root shell on eight edges and norm four on $45$. For matrix size $N$, the independent centered GUE coefficient matrices have covariance
\begin{equation}\label{eq:covariance}
\mathbb E[(G_{e,a})_{ij}(G_{f,b})_{kl}]
=\frac{\delta_{ef}\delta_{ab}\delta_{il}\delta_{jk}}{N}.
\end{equation}
The field covariance is the shell projector kernel divided by $N$. The operator is positive semidefinite even though its kernel can have negative pointwise values. The construction uses only finitely many independent Gaussian coefficients.

At vertex $v$, with a fixed cyclic order of its incident species, take the unnormalized real trace, $\ReTr=\operatorname{Re}\Tr$, and the observable
\begin{equation}\label{eq:observables}
O_v=\int_M\ReTr\left(\prod_{e\ni v}X_e(x)\right)\dd v_M(x).
\end{equation}
Every species occurs twice in $\prod_v O_v$, forcing the spatial Wick graph to be exactly the prism. A proper nonempty vertex subset has an edge crossing its complement, so one species occurs only once in its moment. That moment vanishes. Every nontrivial partition in the joint cumulant formula therefore vanishes, and $\kappa_6(O_0,\ldots,O_5)=\mathbb E\prod_v O_v$.

Each real trace averages the two opposite cyclic orders. The $2^6=64$ ribbon systems have genus counts $(2,38,24)$ for genera $(0,1,2)$. A direct enumeration is reproduced in Appendix~\ref{app:ribbon}. Since $V=6$, $E=9$, Euler's formula gives $F-E=-4-2g$. With covariance \eqref{eq:covariance} and unnormalized traces,
\begin{equation}\label{eq:cumulant}
\kappa_6=\left(\frac{1}{32}N^{-4}
+\frac{19}{32}N^{-6}+\frac{3}{8}N^{-8}\right)C_4.
\end{equation}
Thus, with $\Delta$ denoting the $E$ value minus the $D$ value,
\begin{equation}\label{eq:cumulantdiff}
\begin{split}
\Delta\kappa_6={}&161\,280N^{-4}
+3\,064\,320N^{-6}\\
&+1\,935\,360N^{-8}.
\end{split}
\end{equation}
At $N=1$ the coefficients sum to $5\,160\,960$, and the leading term is planar.

This observable uses nine separately filtered species and a specified covariance and trace normalization. It is an exact finite Gaussian exhibit, not a general experimental procedure for reading every network invariant from an ordinary unfiltered field. The graph cycle rank $9-6+1=4$, the ribbon genus $g$, and the genus of a Riemann surface in theta-function comparisons are different quantities.

\section{A certified finite common-time probe}\label{sec:effective}
The preceding shell coefficient gives an existential subdivision witness at each fixed clock. We now specify one graph, an interval of common clocks, and a positive absolute margin for the same fixed torus pair. No spectral filtering or compactness argument is used for this certificate.

For an integer $k\ge1$, form $G_k$ from the prism \eqref{eq:prismedges} by replacing each of its first eight edges by a path of $330k$ edges and replacing $45$ by a path of $k$ edges. All internal vertices are fresh. Write $T_E=\R^{16}/\Lambda_E$ and $T_D=\R^{16}/\Lambda_D$.
\begin{theorem}[Explicit common-clock torus discriminator]\label{thm:finiteprobe}
For every integer $k\ge1$, the graph $G_k$ is connected, simple, planar and subcubic, with
\[
|V(G_k)|=2641k-3,\qquad |E(G_k)|=2641k.
\]
If the \emph{same} clock $\tau$ is used on both tori and
\begin{equation}\label{eq:clockinterval}
\frac{\log26}{330k\,4\pi^2}\le\tau\le
\frac{\log27}{330k\,4\pi^2},
\end{equation}
then
\begin{equation}\label{eq:commonclockgap}
I_{G_k}(T_E,\tau)-I_{G_k}(T_D,\tau)>6\times10^{-18}.
\end{equation}
Errors of absolute size at most $2\times10^{-18}$ in each observation leave a reported $E$-minus-$D$ difference greater than $2\times10^{-18}$. At the left endpoint in \eqref{eq:clockinterval}, the true gap is greater than $1.1\times10^{-17}$.
\end{theorem}
\begin{proof}
Subdividing preserves connectedness, simplicity, planarity and the original six degree-three vertices; all new vertices have degree two. The vertex count is $6+8(330k-1)+(k-1)$ and the edge count is $8\cdot330k+k$.

Successive integration of internal path vertices and the heat-semigroup identity give exactly
\[
I_{G_k}(T_L,\tau)=P_P(T_L;330k\tau,k\tau),
\]
where the shorthand on the right assigns its first argument to the first eight prism edges and its second to $45$. Put
\[
t=330k\tau,\quad \varepsilon=k\tau,\quad
q=e^{-4\pi^2t},\quad s=4\pi^2\varepsilon.
\]
The interval \eqref{eq:clockinterval} gives $1/27\le q\le1/26$ and
\[
0<s\le\frac{\log27}{330}<\frac1{100}.
\]
For an elementary exact certificate of the last inequality, the Taylor polynomial satisfies
$\sum_{j=0}^{9}(33/10)^j/j!>27$, so $e^{33/10}>27$ and $\log27<33/10$.
Lemma~\ref{lem:prismfinite} in Appendix~\ref{app:finiteprobe} proves the stated uniform and endpoint gaps for these ordinary prism kernels. Subtracting the two observation-error bounds proves the reported margin.
\end{proof}

For $k=1$ this is one explicitly specified graph with 2,638 vertices and 2,641 edges. For $k=2$ it has 5,279 vertices and 5,282 edges and is bipartite. More generally, $G_k$ is bipartite whenever $k$ is even: every replacement path then has even length, so all six original vertices may have the same color. Every cycle traverses complete replacement paths, since their internal vertices have degree two. Its girth is exactly $990k$. The original triangular cycles have three long paths. A cycle using the short path $45$ has at least three long paths, because $4,5$ have no common neighbor, hence length at least $991k$; every other cycle has at least three long paths. Therefore any prescribed finite girth lower bound is achieved by choosing an explicit sufficiently large even $k$. The allowed clock interval scales as $1/k$.

This is a finite certificate on the two-element geometric family $\{T_E,T_D\}$. It does not replace the infinite unknown-clock calibration in Theorem~\ref{thm:main}: independently varying clocks on the two inputs are not covered. The graph is large, the tolerance is extremely small, and no practical measurement resolution or efficient raw-value evaluation algorithm is claimed. In particular, ordinary double-precision subtraction of the nearly equal raw values is not the certificate. The degree-two vertices are essential; the unsubdivided cubic prism with one common time has not been certified here.

\section{Finite accuracy and finite exact data}\label{sec:finite}
The infinite family in Theorem~\ref{thm:main} gives qualitative finite accuracy on compact classes. Qualitative inverse continuity on compact smooth geometric classes, including geometry and time jointly, also appears in Assaad~\cite[Proposition C.4 and Corollary C.5]{assaad2}. The proposition below applies the compactness argument to the restricted probes of Theorem~\ref{thm:main} at fixed time; it is not a finite exact inverse theorem.

\begin{proposition}[Qualitative finite accuracy]\label{prop:compact}
Fix a closed connected smooth manifold $S$, a $C^\infty$-compact family $\mathcal K$ of positive smooth metrics on it, and $\tau>0$. For every $\varepsilon>0$ there are permitted graphs $F_1,\ldots,F_m$ and $\delta>0$ such that, for $g,h\in\mathcal K$,
\begin{equation}\label{eq:finiteaccuracy}
\max_{j\le m}|I_{F_j}(g,\tau)-I_{F_j}(h,\tau)|<\delta
\ \Longrightarrow\ d_{\rm GH}((S,g),(S,h))<\varepsilon.
\end{equation}
\end{proposition}
\begin{proof}
Each fixed positive-time network value is continuous under smooth metric convergence by smooth heat-kernel convergence and volume convergence. Gromov--Hausdorff distance is continuous under uniform comparison of positive metric tensors. The pairs in $\mathcal K^2$ at distance at least $\varepsilon$ form a compact set. Each such pair is separated by one graph, by Theorem~\ref{thm:main}. Finitely many corresponding open sets cover that compact set. The maximum of the selected absolute discrepancies is positive there and attains a positive minimum. Any smaller $\delta$ works. If the set is empty the assertion is immediate.
\end{proof}
There is no computable graph count, graph-size bound, tolerance, or noise rate in this compactness argument. A precompact family whose closure contains collapsed or singular metrics does not satisfy the stated hypothesis.

\begin{proposition}[No finite exact list on a compact class]\label{prop:nofinite}
There is one $C^\infty$-compact constant-area family $\mathcal K_*$ of metrics on a fixed closed connected surface for which every fixed finite list of continuous real-valued measurements has a collision between nonisometric members.
\end{proposition}
\begin{proof}
Choose a compact Riemann surface of genus at least two with no nonidentity conformal automorphisms and no anticonformal automorphisms; such surfaces exist~\cite[Sections 2.2--3, pp.~145--147]{turbek}. Let $g_0$ be its hyperbolic metric of area $A$. Choose real smooth mean-zero $L^2(g_0)$-orthonormal functions $f_j$ and positive numbers
\begin{equation}\label{eq:decay}
c_j\le\frac{2^{-j}}{1+\max_{0\le r\le j}\norm{f_j}_{C^r}}.
\end{equation}
For $a\in[-1,1]^{\N}$, define
\begin{equation}\label{eq:conformal}
\begin{split}
u_a&=\sum_j c_ja_jf_j,\qquad
Z_a=A^{-1}\int_S e^{2u_a}\dd v_{g_0},\\
g_a&=Z_a^{-1}e^{2u_a}g_0.
\end{split}
\end{equation}
The series and all derivatives converge uniformly over the cube. A finite-head and uniform-tail argument makes $a\mapsto g_a$ continuous into $C^\infty$, so its image is compact, positive and constant-area.

Any isometry between two of these metrics is conformal or anticonformal for the fixed surface structure. It must be the identity. Equality $g_a=g_b$ makes $u_a-u_b$ constant; its $g_0$-mean is zero, so orthonormality and $c_j>0$ force $a=b$. Given $k$ continuous scalars, restrict the first $k+1$ coordinates to the unit sphere $S^k$, with all later coordinates zero. Borsuk--Ulam~\cite[Satz II, p.~178]{borsuk} gives equal values at an antipodal pair $a,-a$. These distinct parameters represent nonisometric metrics.
\end{proof}
The two propositions are compatible: the collision pair can become close as the finite list grows. They neither prohibit exact reconstruction on a finite-dimensional model class nor cover discontinuous or arbitrary adaptive measurement schemes. A whole function-valued time curve is not one real-valued scalar in Proposition~\ref{prop:nofinite}.

\section{Proof dependencies and verification}\label{sec:verification}
The geometric inference proceeds from exact planar spectral contractions to a smooth action, a nonzero mixing coefficient and a commutative target row. Sections~\ref{sec:category}--\ref{sec:row} keep the old-object Hom spaces exact after completion, establish spectral convergence before multiplication, retain every product output block, preserve mixing under Haar reduction and recover only coefficients landing in the selected connected component. Tannaka duality, the local jet theorem and unique continuation are external mathematical inputs with the hypotheses specified there.

The analytic proof is not a formal certificate of geometric reconstruction; specialist review of the category construction and functional-analytic passage remains appropriate. The exact computations support the stated finite examples and identities. A separate Lean supplement checks 30 public finite theorems, supported by 48 row certificates: selected compatibility-graph identities and counts, ribbon-permutation enumeration, scalar normalization identities and finite matrix path composition. It does not formalize the Gaussian/Wick derivation, the category-to-smooth-action bridge or any infinite-dimensional geometric reconstruction theorem. Root-system enumeration, quantum isomorphism and universal decorated-planar cancellation are also outside the Lean supplement. Scalar spectral identities do not amount to a formal proof of the full matrix functional-calculus argument. The proofs use only the standard Lean axioms of propositional extensionality, classical choice and quotient soundness as needed; no custom axioms, placeholders or native-decision shortcuts are used.

The recovered finite Lean sources remain in the evidence. A fresh replay checks seven of the eight original compilation modules byte-for-byte; the homomorphism-count module uses a documented equivalent row-certificate split to meet the same resource limits. The additional finite-probe layer has 34 scalar, algebraic, and conditional theorems (including earlier fallback interfaces), and the common-clock layer adds nine; they do not formalize the theta identities, infinite Schur/trace arguments, graph topology, or heat-semigroup interpretation. Their exact declarations and resource limits are listed separately. The evidence package supplies the exact root and ribbon calculations, primary-source versions and coverage limits, executable controls and their outputs. Floating circle-clock and component-mixture checks are diagnostics rather than general error estimates. The finite quantum-isomorphic pair and the all-root prism equality are negative controls (Appendices~\ref{app:finitepair} and~\ref{app:ribbon}).

The general reconstruction requires infinitely many exact scalars and supplies neither an effective noisy inverse nor an efficient reconstruction algorithm. The separate fixed-pair certificate in Section~\ref{sec:effective} has explicit absolute-noise bounds and uses ordinary scalar heat kernels, but not a single-field experimental readout. Neither result establishes reconstruction using only cubic graphs. Proposition~\ref{prop:compact} gives qualitative finite accuracy on a smooth compact class; Proposition~\ref{prop:nofinite} rules out a fixed finite exact list of continuous scalars on the specified compact family.

\appendix
\section{Spectral convergence details}\label{app:bounds}
Here are explicit bounds for the two different convergence uses in the proof. On a fixed closed $d$-manifold, elliptic regularity and Sobolev embedding give, for every integer $r\ge0$, constants $A_r,C_r$ with
\begin{equation}\label{eq:elliptic}
\norm e_{C^r}\le C_r(1+\lambda)^{A_r}\norm e_2
\quad(e\in H_\lambda).
\end{equation}
Weyl counting gives $\sum_{\lambda\le L}m_\lambda=O((1+L)^{d/2})$ and in particular $m_\lambda=O((1+\lambda)^{d/2})$.

For the spectral contraction of a graph with $v$ vertices,
\begin{equation}\label{eq:Zbound}
|Z_F((\lambda_e))|
\le \Vol(M)^v\prod_{e\in E(F)}
\left[C_0^2m_{\lambda_e}(1+\lambda_e)^{2A_{\!*}}\right].
\end{equation}
Indeed, $\norm{\Pi_\lambda}_\infty\le C_0^2m_\lambda(1+\lambda)^{2A_{\!*}}$, including on the diagonal for loops. Multiplication by $\prod_e e^{-t_e\lambda_e}$ makes the sum of these bounds finite for every $t_e>0$. The graph is fixed; no uniform bound in graph size is asserted. This proves finite total variation in \eqref{eq:signedmeasure} and legitimizes the positive-time expansion. Here $A_{\!*}$ is the exponent in \eqref{eq:elliptic} for $r=0$.

For the action estimate on $X=M\sqcup N$, use $d_\lambda=2m_\lambda$. It obeys the same Weyl bounds, with changed constants. Cauchy--Schwarz with the convention \eqref{eq:sobolev} gives
\begin{equation}\label{eq:CSdetail}
\begin{split}
&\sum_\lambda d_\lambda(1+\lambda)^{A_r}\norm{P_\lambda f}_2\\
&\quad\le\left[\sum_\lambda d_\lambda^2(1+\lambda)^{2A_r-s}\right]^{1/2}
\norm f_{H^s}.
\end{split}
\end{equation}
A dyadic interval of eigenvalues has at most $O(2^{kd/2})$ distinct labels and each squared multiplicity is $O(2^{kd})$. Thus the bracket is finite whenever $s>2A_r+3d/2$. This deliberately coarse bound is sufficient. Absolute convergence in every $C^r$ norm, including for tails, follows. It never asserts a bounded inverse for $e^{-t\Delta}$.

For $F\in C^\infty(X;\Q)$, its Bochner coefficient $c_{\lambda,a}=\int_X e_{\lambda,a}F$ obeys
\begin{equation}\label{eq:banachcoeff}
\norm{c_{\lambda,a}}
\le (1+\lambda)^{-k}\Vol(X)^{1/2}
\norm{(1+\Delta)^kF}_\infty.
\end{equation}
Integration by parts is valid componentwise and then in the Banach norm. With $k$ sufficiently large relative to $r$, the differentiated spectral expansion converges absolutely. Applying every bounded linear functional on $\Q$ identifies its sum with $F$ by scalar spectral completeness. This proves the Banach-valued spectral density used in \eqref{eq:density}.

Volume preservation also yields injectivity of the action. If $\alpha(f)=0$, then
\begin{equation}\label{eq:injective}
\left(\int_X\otimes\id\right)\alpha(|f|^2)
=\left(\int_X |f|^2\right)1=0,
\end{equation}
so $f=0$. The same reasoning applies after reduction, because the volume identity remains valid. Thus faithful-Haar reduction does not introduce a hidden loss of injectivity of the manifold action.

\section{A simple-spectrum route without square anchors}\label{app:simple}
This independent special case helps identify what the general categorical argument must accomplish. Assume $M,N$ are connected and every eigenspace is one-dimensional. Choose real normalized eigenfunctions with the constant mode positive and write
\begin{equation}\label{eq:triple}
C_{ijk}=\int_M e_i e_j e_k\,\dd v.
\end{equation}
The three-edge theta multigraph determines $C_{ijk}^2$. Thus the data determine the magnitudes and the common nonzero triple support $S$.

Take finitely many triples $\alpha_1,\ldots,\alpha_m\in S$, allowing repetition, such that every mode index occurs an even number $n_i$ of times among their legs. A planar multistar with one hub and $m$ outer vertices, three parallel edges from each outer vertex to the hub, measures
\begin{equation}\label{eq:hub}
\left(\prod_{r=1}^mC_{\alpha_r}\right)E_n,
\qquad E_n=\int_M\prod_i e_i^{n_i}\,\dd v.
\end{equation}
A planar bouquet with $n_i/2$ loops labeled $i$ measures $E_n$. By unique continuation, each nonzero eigenfunction has a dense open nonzero set. Finitely many such sets intersect, and all exponents are even. The integrand is positive on a nonempty open set and nonnegative everywhere, so $E_n>0$. Dividing recovers every even-parity triple monomial.

For $\alpha=(i,j,k)\in S$, the ratio $r_\alpha=C^N_\alpha/C^M_\alpha$ is a sign. Let $p_\alpha$ be its mode-incidence vector over $\mathbb F_2$, recording odd multiplicities. The recovered monomials imply
\begin{equation}\label{eq:parity}
\sum_r p_{\alpha_r}=0\quad\Longrightarrow\quad\prod_r r_{\alpha_r}=1.
\end{equation}
Consequently the assigned signs define a linear functional on the span of the $p_\alpha$. Extend it to the vector space of finitely supported mode vectors. Its coordinate values give signs $s_i$ with
\begin{equation}\label{eq:gauge}
C^N_{ijk}=s_i s_j s_k C^M_{ijk}.
\end{equation}
The positive constant triple fixes $s_0=1$. The spectral unitary $e_i^M\mapsto s_i e_i^N$ therefore preserves all projected products. This multiplicative endpoint has the scalar cubic antecedent in Assaad~\cite[Remark 5.7]{assaad2}. The convergence and square-root arguments of Section~\ref{sec:smooth} give a smooth multiplicative Laplace intertwiner, and Section~\ref{sec:row} gives an isometry.

This proof uses even hub integrals, not nonzero square anchors $C_{irr}$. Reflection-odd modes can have all square anchors zero. Nor does it prove that absolute triple magnitudes alone determine the manifold: the hub products contain extra sign information. Its positivity step is specific to eigenfunctions on a connected manifold; it must not be transferred to arbitrary finite arrays. It is a special-case alternative, not a replacement for the arbitrary-multiplicity proof.

\section{The finite quantum countercontrol}\label{app:finitepair}
The finite laboratory is the complement presentation of the published magic-square inconsistency construction~\cite{atserias}, not a new pair of finite graphs. We specify the matrices and the reduction needed here.

Let $x_{ij}\in\mathbb F_2$, $1\le i,j\le3$, be the nine variables of a square. Order its six constraints as the three row sums followed by the three column sums. For the $+$ system all right-hand sides are zero; for the $-$ system only the last column sum is one. A vertex is a pair $(c,a)$ of a constraint and a satisfying assignment to its three variables. There are four assignments per constraint and 24 vertices in either system. Define the symmetric matrix $A_\pm$ by
\begin{equation}\label{eq:compatibility}
(A_\pm)_{(c,a),(d,b)}=
\begin{cases}
1,&c\ne d,\quad a|_{c\cap d}=b|_{c\cap d},\\
0,&\text{otherwise}.
\end{cases}
\end{equation}
Agreement is vacuous for two different rows or two different columns. Thus each graph is 14-regular. The magic-square quantum isomorphism preserves the six constraint blocks: the strategy in~\cite[Theorem 6.3, proof of (i)$\Rightarrow$(ii)]{atserias} leaves the constraint label unchanged, and Theorem~6.4 supplies the magic-square example. Taking graph complements preserves this property. In particular it intertwines both adjacency and every diagonal block-indicator matrix. The planar intertwiner theorem~\cite{mancinska} then gives equality of planar contractions even with arbitrary unary block indicators: these indicators are additional intertwiners, so the same noncrossing diagram argument applies. This is the block-preserving version of planar equivalence used below.

Let $S$ be the $24\times6$ matrix with $S_{(c,a),d}=\delta_{cd}$, and put $P=SS^{\mathrm T}/4$, the orthogonal projection onto block-constant vectors. With $J_3$ the all-ones matrix, both systems have quotient
\begin{equation}\label{eq:finitequotient}
Q=\begin{pmatrix}
4(J_3-I_3)&2J_3\\
2J_3&4(J_3-I_3)
\end{pmatrix}.
\end{equation}
Counting compatible assignments once and twice gives
\begin{equation}\label{eq:finiteblockidentities}
A_\pm S=SQ,\qquad A_\pm^2-4I_{24}=SRS^{\mathrm T},
\quad R=\frac{Q^2-4I_6}{4}.
\end{equation}
Indeed, within a block, the entries of $A^2$ are 14 on the diagonal and 10 off it; between distinct row blocks or distinct column blocks they are 7; between a row and a column block they are 8. These values do not depend on the parity system. Consequently $A_\pm^2=4I$ on $\ker P$. On $\operatorname{ran}P$, the isometry $S/2$ identifies $A_\pm$ with $Q$.

For any complex-valued function $f$ defined on the common finite spectrum, set
\begin{equation}\label{eq:finiteab}
a=\frac{f(2)+f(-2)}2,\qquad
b=\frac{f(2)-f(-2)}4.
\end{equation}
Functional calculus on the two orthogonal summands gives
\begin{equation}\label{eq:finitedecomposition}
\begin{aligned}
f(A_\pm)&=aI_{24}+bA_\pm+\tfrac14 S B_f S^{\mathrm T},\\
B_f&=f(Q)-aI_6-bQ.
\end{aligned}
\end{equation}
The last term is identical for the two systems and block-constant in both indices. The argument uses only finite spectral values, not analyticity of $f$.

Expand the $K_{3,3}$ contraction using the three terms in \eqref{eq:finitedecomposition} on every edge. An $I$ edge identifies its endpoint indices, hence contracts that edge. A block-constant edge can be written as a sum of products of its two endpoint block indicators, hence deletes that edge and inserts unary weights. Every term other than the nine-$A$ term therefore factors through a graph obtained by deleting or contracting at least one edge of $K_{3,3}$. Each one-edge deletion or contraction is planar, and further such operations preserve planarity. The remaining edges carry adjacency, with possible unary block weights; the block-preserving planar equivalence makes their two values equal. Terms containing incompatible indicators vanish on both sides. Only the nine-$A$ term survives in the difference.

For reproducibility, the base counts can be evaluated directly from the matrices above by
\begin{equation}\label{eq:finitebasecount}
\operatorname{hom}(K_{3,3},A)
=\sum_{u,v,w=1}^{24}
\left(\sum_{z=1}^{24}A_{uz}A_{vz}A_{wz}\right)^3.
\end{equation}
Exact integer summation gives
\begin{equation}\label{eq:finitehom}
\begin{aligned}
\operatorname{hom}(K_{3,3},A_+)&=2\,088\,192,\\
\operatorname{hom}(K_{3,3},A_-)&=2\,087\,040.
\end{aligned}
\end{equation}
Writing $\Delta$ for the $+$ value minus the $-$ value, the cancellation proves
\begin{equation}\label{eq:finitefunctional}
\Delta\operatorname{hom}(K_{3,3},f(A))=1152b^9.
\end{equation}
For independent edge functions $f_e$, apply the same decomposition separately on each edge; the result is $1152\prod_e b_e$, where $b_e=(f_e(2)-f_e(-2))/4$. Thus the universal identity follows from planar cancellation, not from sampling spectral functions. Exact finite checks and a cleared-polynomial certificate provide additional arithmetic controls.

For covariance $C=(\mu I-A)^{-1}$ with $\mu>14$, $C$ is positive definite and $b=(\mu^2-4)^{-1}$. More explicitly, take nine independent centered Gaussian Hermitian matrix fields, one per edge, on the 24 spatial vertices, with covariance
\begin{equation}\label{eq:finitecov}
\mathbb E[(X_e(x))_{ij}(X_f(y))_{kl}]
=\frac{\delta_{ef}C_{xy}\delta_{il}\delta_{jk}}{N}.
\end{equation}
At each graph vertex, sum over its spatial index $x$ the unnormalized real trace of the three incident fields in a fixed cyclic order. Every species occurs twice, so the same connected species-forcing argument as in Section~\ref{sec:gaussian} makes the joint sixth cumulant equal to the full moment. The resulting cumulant difference is
\begin{equation}\label{eq:finitecum}
\Delta\kappa_6=
\frac{720N^{-6}+432N^{-8}}{(\mu^2-4)^9}.
\end{equation}
Its ribbon genus counts are $(40,24)$ in genera $(1,2)$; there is no planar term. This finite countercontrol explains why planar equality is not generically classical. The smooth prism \eqref{eq:cumulantdiff} has a different graph, different covariance, and a nonzero planar term. Its normalization must not be copied from \eqref{eq:finitecum}.

\section{Exact prism calculations}\label{app:ribbon}
The executable evidence uses doubled integer coordinates. The 112 $D_8$ roots are vectors with two entries $\pm2$ and the rest zero. Adding the 128 sign vectors $(\pm1,\ldots,\pm1)$ with an even number of minus signs gives the 240 doubled $E_8$ roots. Place these in either orthogonal eight-dimensional block to obtain the 480 roots of $E_8\oplus E_8$. The doubled $D_{16}$ roots have two entries $\pm2$ among sixteen positions, giving $4\binom{16}{2}=480$.

All doubled roots have squared norm eight. Two are adjacent precisely when their dot product is four. Each root has 56 neighbors. Set intersections give $(A^2)_{rs}$, while $(16-2r\cdot s)/4$ is their original squared distance. Exact integer summation yields Table~\ref{tab:roots} and \eqref{eq:rootcertificate}. For example, at distance four the $E_8\oplus E_8$ pinned-root histogram has 126 vertices with 12 common neighbors and 240 with zero. On the $D_{16}$ side it has 364 with four common neighbors and two with 28. Both methods include all 480 possible target roots.

For the matrix check, label each of the three matrix-index corners at each vertex. For every choice of the two cyclic orientations at the six vertices, identify the end index of one occurrence of each species with the start index at its other occurrence, and vice versa, as prescribed by \eqref{eq:covariance}. A union-find data structure counts the remaining free index classes $F$. For the prism, $F=5,3,1$ occurs $2,38,24$ times. The resulting powers $N^{F-9}$ and averaging factor $1/64$ give \eqref{eq:cumulant}. A matrix-index implementation agrees with the face-permutation enumeration.

The finite checks use Python integer arithmetic and exact rational fractions. They establish the listed root counts, orientation counts and normalization identities. They do not establish the category construction, the local theorem, or arbitrary-manifold reconstruction. The retained negative controls include the all-root equality in Table~\ref{tab:roots} and a nonneutral cubic-padding test: adding a fixed-time gadget generally inserts a nonconstant rooted weight. Such a failed shortcut is not evidence against every possible future 3-regular reconstruction theorem.

\section{An unfiltered prism certificate}\label{app:finiteprobe}
For the prism in \eqref{eq:prismedges}, write $P_P(T_L;t,\varepsilon)$ for the ordinary scalar-heat network with its first eight times equal to $t$ and ninth time $\varepsilon$. All kernels remain unfiltered. Set
\[
\Delta_P(t,\varepsilon)=P_P(T_E;t,\varepsilon)-P_P(T_D;t,\varepsilon).
\]
\begin{lemma}\label{lem:prismfinite}
If $q=e^{-4\pi^2t}\in[1/27,1/26]$ and $0<s=4\pi^2\varepsilon\le1/100$, then $\Delta_P(t,\varepsilon)>6\times10^{-18}$. At $q=1/26$, the bound is greater than $1.1\times10^{-17}$ throughout the same range of $s$.
\end{lemma}
The following proof is independent of the general category-to-isometry theorem. Classical low-degree theta equalities are imported explicitly; finite enumeration, scalar inequalities and infinite-tail arguments have distinct verification scopes.

\subsection{Fourier flows and exact cancellation}
Because both lattices are self-dual,
\[
 K_t(x,y)=\sum_{k\in L}e^{-4\pi^2t\norm{k}^2}e^{2\pi i\langle k,x-y\rangle}.
\]
Integration imposes the integer incidence equations. On a connected graph of cycle rank $g$, an integral cycle basis expresses the network as a degree-$g$ lattice theta series at a positive-definite imaginary argument. Absolute convergence follows from strictly positive times. Isolated vertices contribute one.

We use the classical identity of the degree-one, -two, and -three theta series of $\Lambda_E$ and $\Lambda_D$, not merely their scalar isospectrality; see~\cite[\S4.2.1, equations (4.30)--(4.31)]{gaberdiel}. Thus every flow network of cycle rank at most three agrees for the two lattices. Disconnected graphs give products, so the same assertion holds when the total cycle rank is at most three.

Fixing a wheel edge momentum to zero is equivalent to deleting that edge. The wheel has cycle rank four and every edge lies on a cycle, so the resulting rank is at most three. The same holds for the prism if any one of its first eight edge momenta is fixed to zero. Further deletions cannot increase rank. Inclusion-exclusion therefore cancels the entire union of these zero-flow sectors in the difference of the two tori. This is an identity used in the proof; no filtered kernel or postprocessed measurement is substituted for $P_P$.

For the wheel choose four inner dual-face potentials $r_0,\ldots,r_3$ and set the exterior potential to zero. Its eight edge momenta are $r_i$ and $r_i-r_{i+1}$, with cyclic subscripts. Put
\begin{equation}\label{eq:energy}
 E(\mathbf r)=\sum_{i=0}^3\norm{r_i}^2+\sum_{i=0}^3\norm{r_i-r_{i+1}}^2,\qquad q=e^{-4\pi^2t}.
\end{equation}
After cancellation, the difference is the difference of the two sums of $q^{E(\mathbf r)}$ over $r_i\ne0$ and $r_i\ne r_{i+1}$. Splitting the hub inserts the diagonal between two opposite inner faces. With an appropriate cyclic labeling the prism sum has the extra factor
\begin{equation}\label{eq:diagonal}
 e^{-s\norm{r_0-r_2}^2},\qquad s=4\pi^2\varepsilon.
\end{equation}
The eight nonzero constraints are unchanged. The diagonal itself may carry zero momentum, as it does in the unfiltered heat kernel.

\subsection{A finite root identity}
On $L\setminus\{0\}$ define the real symmetric, entrywise-nonnegative matrix
\[
 H_{r,u}=\begin{cases}
 q^{(\norm r^2+\norm u^2)/2+\norm{r-u}^2},&r\ne u,\\
 0,&r=u.
 \end{cases}
\]
Its fourth trace is the constrained wheel sum. Let $A_L(q)$ denote its principal block on the 480 roots, which have squared norm two.
\begin{lemma}\label{lem:root}
For all real $q$,
\begin{equation}\label{eq:rootpoly}
 D_0(q):=\Tr A_{\Lambda_E}(q)^4-\Tr A_{\Lambda_D}(q)^4
 =5160960q^{16}(1-q^2)^8.
\end{equation}
If
\[
 F_L(q,z)=\sum_{r,u\text{ roots}}\bigl(A_L(q)^2\bigr)_{r,u}^2 z^{\norm{r-u}^2},
\]
then the stronger bivariate identity is
\begin{equation}\label{eq:bivariate}
 F_{\Lambda_E}(q,z)-F_{\Lambda_D}(q,z)=D_0(q)z^4.
\end{equation}
For every nonzero vector $r$, the number of ordered root pairs $a+b=r$ is at most 56; if $r$ is not a root, it is at most 30.
\end{lemma}
\begin{proof}
Here is a short finite certificate and an explanation of its polynomial factor. Construct $D_n$ roots as $\pm e_i\pm e_j$ for $i<j$. Construct the $E_8$ roots by adjoining to the $D_8$ roots the vectors $(\pm\tfrac12)^8$ with an even number of minus signs. The $E_8\oplus E_8$ roots lie in either summand. The norm-two roots of $D_{16}^{+}$ are exactly the $D_{16}$ roots.

Let $R$ be the root adjacency matrix, with $R_{ab}=1$ when $\norm{a-b}^2=2$, and let $P$ be the antipodal permutation. Write $J$ for the all-ones matrix. The four possible nonzero root distances give
\begin{equation}\label{eq:Adecomp}
 A_L=q^6(J-I)+(q^4-q^6)R+(q^8-q^6)PR+(q^{10}-q^6)P.
\end{equation}
The matrices commute, and $RJ=56J$, $PJ=J$. The following exact traces suffice:
\begin{center}
\begin{tabular}{crrrr}
\toprule
$k$ & $\Tr R_E^k$ & $\Tr R_D^k$ & $\Tr PR_E^k$ & $\Tr PR_D^k$\\
\midrule
0 &480&480&0&0\\
1 &0&0&0&0\\
2 &26880&26880&0&0\\
3 &725760&725760&26880&26880\\
4 &29836800&24675840&10160640&4999680\\
\bottomrule
\end{tabular}
\end{center}
On the $P=+1$ subspace, the coefficient of $R$ in the part of~\eqref{eq:Adecomp} not containing $J$ is $q^4(1-q^2)^2$. On the $P=-1$ subspace it is $q^4-q^8$. The trace differences through power three vanish on both subspaces. At power four the difference is $5160960$ on the positive subspace and zero on the negative subspace. Contributions containing $J$ agree, since its rank, its products with $R,P$, and its eigenvalue 480 agree. Expansion proves~\eqref{eq:rootpoly}.

For completeness, root-sum enumeration gives the following nonzero sums. Each entry is ``number of vectors $\times$ ordered decompositions per vector.''
\begin{center}
\begin{tabular}{cll}
\toprule
$\norm r^2$&$E_8\oplus E_8$&$D_{16}^{+}$\\
\midrule
2 &$480\times56$ &$480\times56$\\
4 &$57600\times2+4320\times14$ &$29120\times6+32\times30$\\
6 &$13440\times2$ &$13440\times2$\\
8 &$480\times1$ &$480\times1$\\
\bottomrule
\end{tabular}
\end{center}
All other nonzero sums have count zero. These tables are exhaustively checked in doubled integer coordinates. The supplied checker also verifies the polynomial by full matrix products and a separate pinned-root summation, using the same root coordinates and distance masks. For the bivariate identity, retain the squared-distance mask $d\in\{0,2,4,6,8\}$ when summing $(A_L^2)_{r,u}^2$. Exact coefficient convolution shows zero difference for $d=0,2,6,8$ and $D_0(q)$ for $d=4$. Both full-matrix and pinned-root summations check this identity. The coefficient list for $D_0$, in degrees $16,18,\ldots,32$, is
\[
 5160960\,(1,-8,28,-56,70,-56,28,-8,1).
\]
All other coefficients, up to the possible degree 40, vanish. These finite computations are distinct from the analytic bounds below.
\end{proof}

\subsection{Theta majorants and a weighted row bound}
The common scalar theta series is
\begin{equation}\label{eq:theta}
 \Theta(q)=1+480\sum_{n\ge1}\sigma_7(n)q^{2n}.
\end{equation}
This is the standard weight-eight Eisenstein series, with its variable replaced by $q^2$; see~\cite{gaberdiel,cohn}. Define
\[
 S(q)=\Theta(q)-1,\qquad T(q)=S(q)-480q^2.
\]
For $0<q\le1/26$, set
\begin{equation}\label{eq:majorants}
 \Tbar(q)=\frac{62080q^4}{1-(2187/128)q^2},\qquad
 \Sbar(q)=480q^2+\Tbar(q).
\end{equation}
All denominators are positive in this range.
\begin{lemma}\label{lem:theta}
The quantities in~\eqref{eq:majorants} respectively bound $T(q),S(q)$ from above.
\end{lemma}
\begin{proof}
The divisor sum satisfies
\[
 \sigma_7(n)\le n^7\sum_{d\ge1}d^{-7}
 \le\frac{97}{96}n^7,
\]
since the latter series is at most $1+2^{-7}+\int_2^\infty x^{-7}\,dx=97/96$. Set $x=q^2$. For $n\ge2$, consecutive terms $n^7x^n$ have ratio at most $(3/2)^7x$; use the geometric bound starting at $2^7x^2$. Multiplying by $480\cdot97/96$ gives $62080x^2/(1-2187x/128)$.
\end{proof}

Apply the weighted Schur test to $H$ with weights $w_r=q^{\norm r^2/2}$. Its weighted row sum is
\begin{equation}\label{eq:rowsum}
 \sum_{u\ne0,r}q^{\norm u^2+\norm{r-u}^2}.
\end{equation}
If $r$ is a root, root inner products give 56 terms with both $u,r-u$ roots. Terms with exactly one root contribute
$732q^6+112q^8+2q^{10}$: there are respectively 366, 56 and 1 roots at squared distance 4, 6 and 8 from a given root, and either summand may be the root. The terms with both summands nonroots are at most $T(q^2)$ by Cauchy--Schwarz. Thus root rows are bounded by
\[
 h_R(q)=56q^4+732q^6+112q^8+2q^{10}+\Tbar(q^2).
\]
If $r$ is not a root, Lemma~\ref{lem:root} bounds the root-root contribution by $30q^4$. In every other term at least one summand is a nonroot. Cauchy--Schwarz, allowing harmless overlap, gives
\[
 h_N(q)=30q^4+2\sqrt{\Tbar(q^2)\Sbar(q^2)}.
\]
Exact rational inequalities at $q_*=1/26$ give
\begin{equation}\label{eq:schurchecks}
 h_R(q_*)\le58q_*^4,\qquad
 4\Tbar(q_*^2)\Sbar(q_*^2)\le(28q_*^4)^2.
\end{equation}
Each normalized row bound $h_R(q)/q^4$, $h_N(q)/q^4$ is nondecreasing for $0<q\le q_*$. This follows immediately after substituting~\eqref{eq:majorants}: the positive rational terms have positive coefficients and denominators $1-aq^j$. Therefore
\begin{equation}\label{eq:schur}
 \norm H\le58q^4\qquad(0<q\le1/26).
\end{equation}

\subsection{The infinite remainder}
Let $Q$ project onto nonroot lattice vectors. Nonnegative closed-walk weights imply
\begin{align}
 0\le\Tr H^4-\Tr A_L^4
 &\le4\Tr(QH^4)\nonumber\\
 &\le4\norm H^2\Tr(QH^2).\label{eq:trace}
\end{align}
The first inequality counts each walk with at least one nonroot vertex at most four times. The second follows from
$\norm{H^2e_r}^2\le\norm H^2\norm{He_r}^2$, summed over nonroot $r$.

Set $d=r-u$. In the trace $\Tr(QH^2)$, both $u$ and $d$ are nonzero and $r=u+d$ is a nonroot. If $u,d$ are both roots, the root-sum table gives their exact contribution
\[
 175680q^{10}+26880q^{12}+480q^{14}.
\]
Otherwise use $q^{\norm r^2}\le q^4$ and drop the condition on $r$. Removing the root-root pairs from the resulting independent product yields
\begin{equation}\label{eq:V}
\begin{aligned}
\Tr(QH^2)&\le V(q),\\
V(q)&:=175680q^{10}+26880q^{12}+480q^{14}\\
&\quad+q^4\bigl(\Sbar(q)\Sbar(q^2)-230400q^6\bigr).
\end{aligned}
\end{equation}
Consequently each nonroot remainder lies in $[0,B(q)]$, where
\begin{equation}\label{eq:B}
 B(q)=4(58q^4)^2V(q).
\end{equation}
In the difference of two lattices only the subtracted remainder can lower the bound. The wheel difference is therefore at least $D_0(q)-B(q)$, not merely $D_0(q)-2B(q)$.

There is no formal infinite-trace manipulation hidden here. The matrix $H$ is Hilbert--Schmidt: for example its squared-entry sum is at most $S(q)^2$ after discarding a factor $q^{2\norm{r-u}^2}\le1$. Weighted Schur gives a bounded self-adjoint operator. The nonnegative walk formulas can also be established on finite lattice truncations and passed to the limit by monotone convergence. These arguments justify every trace in~\eqref{eq:trace}.

\subsection{An exact ninth-edge factor and a uniform margin}
For root potentials the two two-edge paths joining opposite potentials $r,u$ contribute $(A_L^2)_{r,u}^2$. The ninth edge contributes $e^{-s\norm{r-u}^2}$. Thus the bivariate identity~\eqref{eq:bivariate}, evaluated at $z=e^{-s}$, gives the exact root-block prism difference
\[
 e^{-4s}D_0(q).
\]
Each lattice's remaining constrained prism sum is nonnegative. Its extra factor lies in $(0,1]$, so its nonroot remainder is no larger than its wheel remainder, already bounded by $B(q)$. Only the subtracted remainder can reduce the difference. Consequently
\begin{equation}\label{eq:lower}
 \Delta_P(t,\varepsilon)\ge e^{-4s}D_0(q)-B(q)
 \ge(1-4s)D_0(q)-B(q),
\end{equation}
using $e^{-4s}\ge1-4s$ and $D_0(q)>0$ for $0<q<1$.

All quantities in the last expression are rational when $q,s$ are rational. At $q_*=1/26$, for any $0<s\le1/100$, use $1-4s\ge24/25$ to obtain
\begin{align}
 D_0(q_*)&=1.1695358548\ldots\times10^{-16},\nonumber\\
 B(q_*)&=1.0088574212\ldots\times10^{-16},\nonumber\\
 G_*&:=\tfrac{24}{25}D_0(q_*)-B(q_*),\nonumber\\
 G_*&=1.1389699944\ldots\times10^{-17}\nonumber\\
 &>1.1\times10^{-17}.\label{eq:pointgap}
\end{align}
Decimals are only displays; all comparisons use exact rational arithmetic.

To obtain a timing interval, divide the lower bound by $q^{16}$. The root term $5160960(24/25)(1-q^2)^8$ decreases with $q$. The normalized tail increases with $q$: explicitly,
\begin{align*}
 \frac{V(q)}{q^{10}}={}&175680+26880q^2+480q^4\\
 &+480\frac{\Tbar(q)}{q^2}+480\frac{\Tbar(q^2)}{q^4}\\
 &+\frac{\Tbar(q)\Tbar(q^2)}{q^6}.
\end{align*}
Each term is nondecreasing, as is
\[
B(q)/q^{16}=4\cdot58^2q^2V(q)/q^{10}.
\]
Therefore, for $1/27\le q\le1/26$ and $0<s\le1/100$,
\begin{align*}
 \Delta_P(t,\varepsilon)&\ge(q/q_*)^{16}G_*\\
 &\ge(26/27)^{16}G_*\\
 &=6.2268101399\ldots\times10^{-18}>6\times10^{-18}.
\end{align*}
The last comparison is exact. This proves Lemma~\ref{lem:prismfinite}. At the endpoint $q_*$, errors at most $5\times10^{-18}$ in each observation still leave a reported difference greater than $10^{-18}$.

\section{Attribution and source scope}\label{app:attribution}
The evidence ledger identifies the exact primary versions inspected. Assaad v1 supplies the fixed-time degree-$\{2,4\}$ theorem and v2 its unknown-time extension. The scalar quadratic--cubic reconstruction argument appears in v1, Remark~8.3, and v2, Remark~5.7; the latter also recovers the time. Assaad v2, Proposition~C.4 and Corollary~C.5, gives the compact-class inverse-continuity antecedent. These attributions do not assert independent certification of all the source proofs.

For the connected proof, the imported statements are Malacarne's exact reconstruction theorem and its infinite-generator construction~\cite{malacarne}, Goswami--Joardar's local commutativity and higher-jet inclusion~\cite{goswami_joardar}, and Aronszajn's strong unique continuation~\cite{aronszajn}. The contribution proposed here is their application to the exact category of closed spectral contractions and the ensuing smooth-action and component-row argument. The global connected smooth-action result of Goswami~\cite{goswami_smooth} is relevant context but is not substituted for the disconnected local argument.

The degree reduction is an analytic adaptation beside the finite work of Cai--Young and Maehara~\cite{cai_subcubic,maehara}, specifically Maehara's Lemma~12 subdivision interpolation; the clock calibration uses the standard heat coefficient~\cite{bgv}; the disconnected extraction uses finite atomic interpolation; and the finite-data statements use compactness and Borsuk--Ulam~\cite{borsuk}. The torus background and theta distinction are classical~\cite{milnor,gaberdiel}. Wick cumulants and ribbon Euler scaling are standard machinery~\cite{gurau}; the nine-species prism and its listed exact coefficients are the concrete exhibit provided here. Priority for that particular integer pair has not been independently established.

\begingroup\interlinepenalty=10000

\endgroup
\end{document}